\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hcentering,width=156mm,height=242mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{tikz}
\definecolor{ink}{RGB}{25,57,79}
\definecolor{sea}{RGB}{0,100,98}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Sheng Bi},
 pdftitle={Centres of monochromatic symmetry in three-colourings of free groups},
 pdfkeywords={Free groups, Ramsey theory, three-colourings, centre of symmetry, finite covering},
 bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\Gamma}
\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}
\newcommand{\hs}{\widehat s}
\newcommand{\CC}{\mathcal C}
\newcommand{\Del}{\Delta}
\newcommand{\adm}{\mathcal A}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[2]
\title[Centres of monochromatic symmetry]{Centres of monochromatic symmetry\\ in three-colourings of free groups}
\author[Sheng Bi]{Sheng Bi}
\thanks{ORCID iD \href{https://orcid.org/0009-0005-7754-9768}{0009-0005-7754-9768}.}
\date{December 28, 2026}
\subjclass[2020]{Primary 05D10. Secondary 20E05}
\keywords{Ramsey theory, free group, monochromatic symmetric set, three-colouring, finite covering}
\begin{document}
\begin{abstract}
For any finite subset of the free group of rank two, Muliarchyk
found a three-colouring in which no element of that subset is the
centre of an infinite monochromatic symmetric set. We prove that
once the colouring is fixed, the centres that do occur satisfy a
finite covering theorem. In any group $\Gamma$ containing a
non-abelian free subgroup, the set $D$ of such centres in a
three-colouring satisfies $\Gamma=K(D\cup D^{-1})K$ for some finite
$K$. If $\Gamma$ is free, every reduced word or its inverse extends
without cancellation to a centre with any prescribed prefix and
suffix. In finite rank the centres with those ends have positive
lower density in word balls. Together with Muliarchyk's construction,
this shows that exactly four colours are needed to avoid all such
centres in a non-abelian free group of at most countable rank.
\end{abstract}
\maketitle

\section{Introduction}

Colour the reduced words of a non-abelian free group with three colours.
Can every word, possibly after inversion, be extended to the centre of
an infinite monochromatic symmetric set by adding a bounded number
of letters at its ends? We show that it can, even if we prescribe
how the centre begins and ends.

In a group $\G$ the symmetry about $c\in\G$ is the involution
$s_c(x)=cx^{-1}c$. A set $A$ is symmetric about $c$ if $s_c(A)=A$.
For a finite colouring $\chi$ put
\[
 E_c(\chi)=\{x\in\G:\chi(x)=\chi(s_c x)\},\qquad
 D_\chi=\{c\in\G:|E_c(\chi)|=\infty\}.
\]
Each colour class in $E_c(\chi)$ is preserved by $s_c$.
Thus $c\in D_\chi$ exactly when some infinite monochromatic set
is symmetric about $c$.

Grigorchuk asked whether $D_\chi$ is nonempty for every finite
colouring of every non-abelian free group. Protasov recorded the
question as Problem~15.78 of the Kourovka Notebook~\cite{KN}.
Gryshko~\cite[Theorem~1]{G} proved the two-colour case.
Muliarchyk~\cite[Theorem~1]{M} answered the general question negatively
by constructing a four-colouring of $F_2$ with $D_\chi=\varnothing$.

For three colours, Muliarchyk~\cite[Corollary~5]{M} showed that for
\emph{each finite} $C\subset F_2$ one can choose $\chi$ with
$C\cap D_\chi=\varnothing$. After Corollary~6 he left open whether a
\emph{single} three-colouring could avoid every centre.
The following theorem answers this question.

\begin{theorem}\label{thm:main}
Let $\G$ contain a non-abelian free subgroup and let
$\chi:\G\to\{0,1,2\}$.
\begin{enumerate}
\item There is a finite $K\subseteq\G$ such that
\begin{equation}\label{eq:cover}
                  \G=K(D_\chi\cup D_\chi^{-1})K .
\end{equation}
\item Suppose $\G$ is free with a given basis. Fix reduced words $P,Q$,
possibly empty. There is a finite list of pairs $(\ell,r)$, with
$\ell$ beginning with $P$ and $r$ ending with $Q$, such that for every
reduced word $y$ some pair and some $\epsilon\in\{1,-1\}$ give
\begin{equation}\label{eq:extend}
                \ell\,y^\epsilon r\in D_\chi
       \qquad\text{with no cancellation in the concatenation.}
\end{equation}
\end{enumerate}
\end{theorem}

Let $\Omega(P,Q)$ be the set of words beginning with $P$ and ending
with $Q$. Solving \eqref{eq:extend} for $y$ gives \eqref{eq:cover} with
$D_\chi$ replaced by $D_\chi\cap\Omega(P,Q)$. Indeed, it suffices to
take for $K$ all the multipliers and their inverses. The dependence
on the colouring is essential. Even with empty $P,Q$, a uniform bound
on the lengths in $F_2$ would, on taking $y=1$, give a fixed finite
ball meeting every $D_\chi$.

\begin{corollary}\label{cor:balls}
Suppose that $\G$ in Theorem~\ref{thm:main} is finitely generated.
For the word balls $B(n)$ of any finite symmetric generating set we have
\[
       \liminf_{n\to\infty}\frac{|D_\chi\cap B(n)|}{|B(n)|}>0.
\]
If $\G$ is free, the same holds for $D_\chi\cap\Omega(P,Q)$.
\end{corollary}
\begin{proof}
Write $D$ for either set and take $K\subseteq B(k)$ as in
\eqref{eq:cover}. If $x=p d^{\pm1}q\in B(n-2k)$ with $p,q\in K$
and $d\in D$, then $|d|\le n$. Since $B(n)=B(2k)B(n-2k)$ for $n\ge2k$,
\[
 |B(n)|\le |B(2k)|\,|B(n-2k)|
         \le 2|B(2k)|\,|K|^2\,|D\cap B(n)|. \qedhere
\]
\end{proof}

Write $\nu(\G)$ for the least number of colours needed to make
$D_\chi$ empty. Banakh and Protasov~\cite[Problem~1.2]{BP} asked whether
$\nu(F_2)$ is finite. See also Banakh~\cite[Problem~8.18]{B}.
A set meeting every $D_\chi$ for three-colourings is called
\emph{3-centerpole}. Write $c_3(\G)$ for the least cardinality of
such a set, with value $\infty$ if none exists~\cite[Definition~1]{BC}.

\begin{corollary}\label{cor:nu}
For $2\le r\le\aleph_0$ one has $\nu(F_r)=4$.
For every rank $r\ge2$ one has $c_3(F_r)=\aleph_0$.
\end{corollary}
\begin{proof}
For $2\le r\le\aleph_0$, Theorem~\ref{thm:main} gives $\nu(F_r)\ge4$.
An embedding into $F_2$ lets us pull back both Muliarchyk's
four-colouring and his three-colouring avoiding the image of any
given finite set~\cite[Corollaries~5 and~6]{M}. Such an embedding
comes from the free family $(b^iab^{-i})_{i\in\Z}$ in $F(a,b)$.

For arbitrary $r\ge2$, a free factor of rank two is 3-centerpole
by restriction of the colouring. Conversely, given any finite set,
choose a finite subset of the basis, of size at least two, generating
a free factor $H$ containing that set. By the preceding paragraph we
can avoid the set in $H$. We extend this colouring to $F_r$ as follows. Outside $H$, the double cosets $HxH$ occur in distinct
inverse pairs. Indeed, removing the longest initial and final subwords
in $H$ leaves the unique representative whose first and last
letters lie outside the basis of $H$ and its inverses. This nonempty
reduced word differs from its inverse. Colour the two cosets in each pair
with different constant colours. Every $s_c$ with $c\in H$ exchanges
the cosets in each pair, so no new coincidences arise.
\end{proof}

\subsection*{Idea of the proof}
For two colours, avoiding every centre forces each reflection $s_c$
to interchange the colours outside a finite set. Even products of
reflections then preserve colours up to finite exceptions. In
particular this holds for left and right translations by commutators
\cite[Lemma~1]{GK}.

For three colours, record the colours of $x$ and $x^{-1}$ as a point
on a hexagon. Under suitable avoidance assumptions a reflection acts
as a half-turn with an error of at most one edge. Adding these errors
as integers lets us detect winding around the hexagon. We compute
the winding of the same conjugation in two ways.

First, four directions in a free subgroup give a commutator $w$ for
which conjugation has odd winding at large powers of $w$. Second,
we express the lifted conjugations by $w$ and by $w^{-1}$ as two
paths of six reflections with a common first step. Six steps suffice for
one full turn. The shared step, however, prevents the two paths from
winding in opposite directions.

The common first reflection is about a point $z$ of our choosing.
Each further index we must test has the form $p z^{\pm1}q$, with
$p,q$ independent of $z$. The contradiction thus tells us where to
find a centre for \emph{each} $z$. We first deduce the covering from this fact.

\section{From finitely many tests to the covering}\label{sec:cover}

Fix a free subgroup $F=F(a,b)$ of $\G$. Testing a candidate centre
$c$ means asking whether $c\in D_\chi$. A fixed finite list of
candidates need not work. We allow a second list obtained by
multiplying an arbitrary input and its inverse on both sides.

\begin{proposition}[Finite tests]\label{prop:tests}
There is a finite inverse-closed set $C_0\subset F$, depending only
on $a,b$, with the following property. If a three-colouring of $\G$
satisfies $C_0\cap D_\chi=\varnothing$, there is a finite $S_0\subset F$
such that
\begin{equation}\label{eq:tests}
       S_0\{z,z^{-1}\}S_0\cap D_\chi\ne\varnothing
                      \qquad\text{for every }z\in\G .
\end{equation}
\end{proposition}

We prove the proposition in Sections~\ref{sec:lift}--\ref{sec:six}.
We choose $C_0$ before the colouring, and $S_0$ after the colouring
but before $z$.

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:tests}]
We can apply the proposition at any translate of $C_0$.
Indeed, for $\chi'(x)=\chi(gxr)$ the identity
$g s_c(x)r=s_{gcr}(gxr)$ gives $D_{\chi'}=g^{-1}D_\chi r^{-1}$.
Consequently, if $gC_0r$ misses $D_\chi$, there is a finite
$S_0\subset F$ such that
\begin{equation}\label{eq:translate}
     g S_0\{z,z^{-1}\}S_0 r\cap D_\chi\ne\varnothing
                       \qquad\text{for every }z\in\G .
\end{equation}

\smallskip
\noindent\emph{Unrestricted centres.}
If $yC_0$ meets $D_\chi$ for every $y$, then $\G=D_\chi C_0^{-1}$.
Otherwise fix $g$ with $gC_0\cap D_\chi=\varnothing$ and use
\eqref{eq:translate} with $r=1$ and $z=y$. Some $g p y^\epsilon q$
is a centre, where $p,q\in S_0$ and $\epsilon=\pm1$. Solving for $y$
gives \eqref{eq:cover} in either case.

\smallskip
\noindent\emph{Prescribed ends.}
Now let $\G$ be free with a given basis. We want both alternatives
to produce reduced concatenations with the prescribed ends $P,Q$.
The difficulty is that $g,r$ must be chosen before we know $S_0$.
We arrange that the concatenations work for \emph{every} multiplier
in $F$.

Choose distinct basis elements $A,B$ of $\G$. From the free family
in the proof of \cite[Corollary~6]{M}, take
\[
                  a=BAB^{-1},\qquad b=B^2AB^{-2}.
\]
Every nonidentity element of $F=F(a,b)$ starts with $B$ and ends
with $B^{-1}$. Indeed, after collecting consecutive powers of the
same generator, a nonempty reduced word in $a,b$ expands to
\[
 B^{i_1} A^{n_1}
 \left(\prod_{j=2}^s B^{i_j-i_{j-1}} A^{n_j}\right) B^{-i_s},
\]
where $i_j\in\{1,2\}$, adjacent indices differ and $n_j\ne0$.
All displayed powers are nontrivial.

Give the input the opposite ends. For each $y$ choose
$e,f\in\{A,A^{-1}\}$ so that $e y f$ is reduced as written.
Each end of a nonempty $y$ excludes at most one choice, and
$e=f=A$ works for $y=1$. Put
\[
                        z_y=B^{-1}e y f B .
\]
Both $z_y$ and $z_y^{-1}$ begin with $B^{-1}$ and end with $B$.
Thus in $p z_y^\epsilon q$, with $p,q\in F$, identical letters
meet at each nonempty junction. No cancellation is possible.

Extend $P$ on the right and $Q$ on the left by at most one letter
each to obtain $P',Q'$ such that $P'A$ and $AQ'$ are reduced.
Put $g_y=P'A z_y A$ and $r=A Q'$. For an input $y$ and a fixed auxiliary word $y_0$, consider
\begin{equation}\label{eq:protect}
       g_y c r,\qquad g_{y_0} p z_y^\epsilon q r
          \qquad(c,p,q\in F,\ \epsilon=\pm1).
\end{equation}
Both concatenations are reduced as written. The letters $A$ separate the outside
words from any adjacent $B^{\pm1}$, and if $c=1$ the two adjacent
copies of $A$ also survive.

Take $C_0$ for this choice of $a,b$. If $g_yC_0r$ meets $D_\chi$
for every $y$, the first family suffices. Otherwise choose $y_0$
with $g_{y_0} C_0 r\cap D_\chi=\varnothing$ and use \eqref{eq:translate} with $g=g_{y_0}$ and $z=z_y$.
The second family in \eqref{eq:protect} then gives a centre for
every $y$, with $p,q\in S_0$. Expanding $z_y$ or $z_y^{-1}$ now
gives \eqref{eq:extend}. In either case only finitely many pairs
$(\ell,r')$ occur, since $(e,f)$ has just four possible values.
\end{proof}

\section{Lifting reflections and translations}\label{sec:lift}

Fix $\chi$ and suppress it in $E_c$. An index is \emph{admissible}
if both it and its inverse lie outside $D_\chi$. Write
\[
       \adm=\G\setminus(D_\chi\cup D_\chi^{-1}),\qquad Jx=x^{-1}.
\]
For the moment assume $1\in\adm$. We compose maps from right to left
and write $[u,v]=uvu^{-1}v^{-1}$ for elements and for maps.

\subsection{The error in a half-turn}
For $x\notin E_1$ let $\alpha(x)\in\Z/6\Z$ be the index, starting at
zero, of $(\chi(x),\chi(Jx))$ in the cycle
\[
         (0,1),\ (0,2),\ (1,2),\ (1,0),\ (2,0),\ (2,1).
\]
This is the cycle of Muliarchyk~\cite[\S2.1]{M} with the orientation
reversed. Exchanging coordinates adds $3$ to the index.

Take $c\in\adm$. Since $Js_c=s_{c^{-1}}J$, the reflection $s_c$
changes both colours in the pair outside the finite exceptional set
\[
                   E_1\cup s_c^{-1}E_1\cup E_c\cup J^{-1}E_{c^{-1}} .
\]
For instance, $(0,1)$ can go only to $(1,0),(1,2),(2,0)$, the
antipodal vertex and its two neighbours (Figure~\ref{fig:hex}).
Relabelling the colours gives the same rule at every vertex.
Thus there is a unique
$d_c(x)\in\{-1,0,1\}$ with
\[
                  \alpha(s_c x)=\alpha(x)+3+d_c(x)\pmod 6 .
\]
Set $d_c(x)=0$ on the exceptional set. In particular $d_1=0$.
We add the errors $d_c$ in $\Z$, retaining the number of full turns
that reduction modulo six would erase.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
\foreach \x/\k in {0/0,7/1}{
 \begin{scope}[xshift=\x cm]
  \foreach \j/\pair in {0/{0,1},1/{0,2},2/{1,2},3/{1,0},4/{2,0},5/{2,1}}{
    \coordinate (v\j) at ({180-60*\j}:1.32cm);
    \node[inner sep=1pt] at ({180-60*\j}:1.97cm) {$(\pair)$};
  }
  \draw[black!45] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle;
  \foreach \i in {0,1,2,3,4,5}{\fill[black!60] (v\i) circle (1.45pt);}
  \ifnum\k=0
    \foreach \i in {2,3,4}{
      \draw[sea,semithick,->,shorten >=4pt,shorten <=4pt] (v0)--(v\i);
      \fill[sea] (v\i) circle (2.8pt);
    }
    \draw[ink,very thick,fill=white] (v0) circle (2.9pt);
    \node[ink] at (0,-2.32) {After reflection};
  \else
    \foreach \i in {1,5}{
      \draw[sea,very thick,->,shorten >=4pt,shorten <=4pt] (v0)--(v\i);
    }
    \foreach \i in {0,1,5}{\fill[sea] (v\i) circle (2.8pt);}
    \node[sea] at (-.12,.87) {$+1$};
    \node[sea] at (-.88,0) {$0$};
    \node[sea] at (-.12,-.87) {$-1$};
    \node[ink] at (0,-2.32) {After subtracting a half-turn};
  \fi
 \end{scope}
}
\end{tikzpicture}
\caption{Starting from $(0,1)$, both coordinates must change. Subtracting
the compulsory half-turn leaves a step of $-1$, $0$ or $1$ in the
clockwise orientation.}
\label{fig:hex}
\end{figure}

\subsection{Lifts and paths}
A lift of a permutation $P$ of $\G$ is a map
\[
       A(x,t)=(Px,t+\Del_A(x))\qquad (x\in\G,\ t\in\Z).
\]
We call $P$ the base map and $\Del_A$ the displacement. We identify
lifts of the same base map when their displacements agree outside
a finite set of base points. This gives a group of classes, since
\[
       \Del_{AB}(x)=\Del_B(x)+\Del_A(Qx)
                  \qquad\text{if $B$ has base map $Q$},
\]
and a permutation pulls a finite set back to a finite set. The lifts
of the identity, which act by vertical translations, form an abelian
subgroup. All equalities of lifts below are in this group of classes
unless representatives are specified.

Let $\hs_c$ lift $s_c$ with displacement $d_c$. A \emph{path} is
a product of such lifts with admissible indices. For a fixed path $A$ of length $m$ with base
map $P$, summing along the path gives, outside a finite set,
\begin{equation}\label{eq:bound}
    |\Del_A(x)|\le m,\qquad
    \Del_A(x)\equiv\alpha(Px)-\alpha(x)-3m\pmod 6 .
\end{equation}
Indeed, if $x=x_0,\ldots,x_m=Px$ are the
successive base points, the corrected indices $\alpha(x_i)-3i$
move by precisely the signed steps $d_c$. For even $m$ and $Px=x$
they form a closed walk on the hexagon. Its \emph{winding number}
is $\Del_A(x)/6$. At a fixed point the inverse path has the opposite
displacement.

\begin{lemma}[Transport of a reflection]\label{lem:transport}
Each $\hs_c$ is an involution. Let $A$ be a path with base map $P$.
If the successive points obtained by following the base path from
$t$, including $t$ and $Pt$, are admissible, then
\begin{equation}\label{eq:transport}
                    A\hs_t A^{-1}=\hs_{Pt}.
\end{equation}
\end{lemma}
\begin{proof}
The base map of $\hs_c^2$ is the identity. By \eqref{eq:bound} its
displacement is a multiple of six of absolute value at most two,
apart from finitely many exceptions. For the single-step identity
\[
                   \hs_c\hs_t\hs_c=\hs_{s_c(t)}
\]
the base maps agree by direct calculation. Both paths have odd length,
so their displacements agree modulo six and differ by at most four
outside a finite set. This proves the identity. Iteration gives
\eqref{eq:transport}.
\end{proof}

The points visited from $t$ in Lemma~\ref{lem:transport} are the
\emph{test points of $A$ at $t$}. They are indices of reflections whose admissibility
we require. They should be distinguished from the base points $x$
where an equality of lifts might fail. The former are specified by
the group words alone, the latter can depend on the colouring.

\subsection{When do commuting maps have commuting lifts?}
A commutator of lifts of commuting maps may still translate the
integer coordinate. We first force this vertical translation to
commute with both lifts. If it were nontrivial, a path of linear
length would then have quadratic displacement.

\begin{lemma}\label{lem:commute}
Let $A,B$ be paths with commuting base maps $P,Q$. Suppose that $P,Q$
belong to the group generated by $\{s_t:t\in V\}$ for a finite set $V$.
If the test points of $[A,B]$ at every $t\in V$ are admissible, then
$[A,B]=1$.
\end{lemma}
\begin{proof}
Write $U=[A,B]$, representing inverse paths by the same reflections
in reverse order. Its base map is the identity. By \eqref{eq:transport},
$U$ commutes with each $\hs_t$ for $t\in V$. It therefore commutes
with some lift of $P$, obtained by spelling $P$ in these reflections.
Any other lift of $P$ differs from this one by a vertical translation,
which also commutes with $U$. Thus $U$ commutes with $A$ and likewise
with $B$.

Let $a_0,b_0$ be the lengths of $A,B$. Fix one integer
$j>2(a_0+b_0)$. Moving $j$ copies of $A$ past $j$ copies of $B$ gives
$[A^j,B^j]=U^{j^2}$. Since $U$ fixes every base point, \eqref{eq:bound}
now gives
\[
              j^2|\Del_U(x)|\le 2j(a_0+b_0)
\]
outside a finite set. The integer $\Del_U(x)$ must vanish there.
\end{proof}

\subsection{Translations in a free subgroup}
Write
\[
             L_p x=px,\qquad R_p x=xp^{-1}.
\]
With this convention both $L$ and $R$ are homomorphisms.
How can we produce a pure left translation using reflections?
The product $s_a s_1$ sends $x$ to $axa$. To cancel the right
factor $a$, follow this by a pair
\[
              s_{d a^{-1}} s_d(x)=d a^{-1}d^{-1}x a^{-1}.
\]
The combined left multiplier is $da^{-1}d^{-1}a$. Taking $d=ab$
gives $h=[a,b]$ and hence
\begin{equation}\label{eq:prefix}
             L_h=s_{aba^{-1}}s_{ab}s_a s_1,\qquad
             R_h=s_1 L_h s_1 .
\end{equation}
The indices, in order of application, are just the successive proper
prefixes of $aba^{-1}b^{-1}$. This realises the commutator translation
in the two-colour argument of Gryshko and Khelif~\cite[Lemma~1]{GK}.
In Section~\ref{sec:six} we
will need the same identity with the initial point $1$ moved to $z$.

Put $k=[a^{-1},b^{-1}]$ and $S=\{h,h^{-1},k,k^{-1}\}$.
The four words in $S$ have distinct first letters. At a junction of
two noninverse words from $S$ no cancellation can occur, since the
first letter of the second word differs from that of the inverse
of the first. Hence $h,k$ freely generate a subgroup $H$. Write
$|\cdot|_S$ for the word length in $H$.

Let $I$ consist of the indices in \eqref{eq:prefix} and in its
counterpart for $k$, together with their inverses. If $I\subseteq\adm$,
replace each reflection by its lift in the two formulas for left
translation. Freeness gives a homomorphism $p\mapsto\LL_p$ on $H$.
Set $\RR_p=\hs_1\LL_p\hs_1$. For the generators, cancel the two
adjacent copies of $\hs_1$. This leaves four reflections on each
side. For inverse letters reverse these paths, and for words
concatenate them. All these paths have even length.

\begin{lemma}\label{lem:fixed}
There is a finite inverse-closed $C_0\subset F$ containing $I$ such
that $C_0\subseteq\adm$ implies $[\LL_p,\RR_q]=1$ for all $p,q\in H$.
\end{lemma}
\begin{proof}
For $s,t\in S$ take the test points of $[\LL_s,\RR_t]$ at every
member of $I$. Adjoin them and their inverses to $I$ to form $C_0$.
These tests use only the base paths. The reflections indexed by $I$
generate a group containing all $L_s,R_t$ by \eqref{eq:prefix}.
Lemma~\ref{lem:commute} gives the assertion for letters and hence
for all words.
\end{proof}

For the rest of the proof of Proposition~\ref{prop:tests} assume that
$C_0\cap D_\chi=\varnothing$. Since $C_0$ is inverse-closed this gives
$C_0\subseteq\adm$. In particular
\[
              \CC_w=\LL_w\RR_w\qquad(w\in H)
\]
is a lift of conjugation $x\mapsto wxw^{-1}$, and
$\CC_{w^{-1}}=\CC_w^{-1}$.

\section{A commutator with odd winding}\label{sec:quad}

For $1\ne w\in H$, conjugation by $w$ fixes every power of $w$. This gives us infinitely
many points at which to measure the winding of the same lift. Any
single point could be exceptional for a later identity of lifts.

\begin{proposition}\label{prop:nonzero}
There are $u,v\in H$ with $w=[u,v]\ne1$ such that
$\Del_{\CC_w}(w^N)$ is a fixed odd multiple of six for all sufficiently
large $N$.
\end{proposition}

\begin{proof}
Choose representatives for $\LL_h,\LL_k$, use their actual inverses
for the inverse letters and extend by multiplication. Use
$\hs_1(x,t)=(x^{-1},t)$ to define representatives for the right
translations by conjugation. Thus inversion interchanges left and
right steps without changing their displacements.

Choose a finite set $E$ containing $E_1$ and all the exceptional
points for \eqref{eq:bound} for the single-letter translations and
for the pointwise equalities $\LL_s\RR_t=\RR_t\LL_s$ with $s,t\in S$.
At a vertex outside $E$ we can thus interchange a left and a right
step without changing the total displacement. Choose an integer $m\ge1$
larger than $|x|_S$ for every $x\in E\cap H$.

\smallskip
\noindent\emph{Four directions.}
The four words in
\[
              \mathcal P=\{h^m,h^{-m},k^m,k^{-m}\}
\]
will be called blocks. For distinct $P,Q\in\mathcal P$, define
$\sigma(P,Q)$ as the displacement along the path
\begin{equation}\label{eq:edge}
         P^{-1}\longrightarrow P^{-1}Q\longrightarrow Q .
\end{equation}
We append $Q$ on the right, then delete $P^{-1}$ on the left, one
letter of $S$ at a time. The middle word is reduced because $P\ne Q$.
An entire block survives throughout, so every vertex avoids $E$.
Inversion takes the path to the reverse of the path defining
$\sigma(Q,P)$. Since reversing a path negates its displacement,
\begin{equation}\label{eq:turn}
 \sigma(Q,P)=-\sigma(P,Q),\qquad
 \sigma(P,Q)\equiv\alpha(Q)-\alpha(P)-3\pmod6 .
\end{equation}
The congruence follows from \eqref{eq:bound} for the even paths
representing the individual letters, and from
$\alpha(P^{-1})=\alpha(P)+3$.

\smallskip
\noindent\emph{Reading the displacement from consecutive blocks.}
Let $W=C_1\cdots C_d$ be a nonempty word in blocks with no adjacent
inverse blocks, even at the cyclic junction. Extend the sequence of
blocks periodically. We claim that for every $N\ge1$,
with the chosen representatives,
\begin{equation}\label{eq:grid}
   \Del_{\LL_{W^{-1}}\RR_{W^{-1}}}(W^N)
               =\sum_{i=1}^d \sigma(C_i^{-1},C_{i+1}).
\end{equation}
The loop on the left appends $W$ on the right and deletes $W$ on
the left. On the right, the term for $C_i,C_{i+1}$ is the displacement
along $C_i\to C_iC_{i+1}\to C_{i+1}$.

To compare them, start at $C_1$ and append $C_2,\ldots,C_{dN}$ to
reach $W^N$. Call this path $\rho$. Follow it by the loop
\[
 C_1\xrightarrow{\rho} W^N
      \xrightarrow{\RR_{W^{-1}}} W^{N+1}
      \xrightarrow{\LL_{W^{-1}}} W^N .
\]
Draw a grid in which the vertex $(j,i)$ represents
$C_{i+1}\cdots C_j$ for $i<j$. A right step appends a block and a
down step deletes the first block. Figure~\ref{fig:grid} shows the
two routes we compare.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.72cm,y=-.39cm,font=\small,>=stealth]
\foreach \i in {0,...,7}{
  \pgfmathtruncatemacro{\a}{\i+2}
  \pgfmathtruncatemacro{\b}{\i+1}
  \fill[sea!6] (\a,\i) rectangle (16,\b);
  \foreach \j in {\a,...,15}{
    \draw[black!23,thin] (\j,\i) rectangle ++(1,1);
  }
}
\draw[ink,very thick] (1,0)--(16,0)--(16,8);
\foreach \j in {4,12}{\draw[ink,very thick,->] (\j,0)--++(.7,0);}
\draw[ink,very thick,->] (16,3)--(16,4.5);
\foreach \i in {0,...,7}{
  \draw[sea,very thick] (\i+1,\i)--++(1,0)--++(0,1);
}
\draw[sea,very thick] (9,8)--(16,8);
\draw[sea,very thick,->] (12,8)--(13,8);
\foreach \i in {1,4,7}{\draw[sea,very thick,->] (\i+1,\i)--++(.78,0);}
\foreach \x/\y in {1/0,8/0,16/0,16/8,9/8}{\fill[ink] (\x,\y) circle (1.65pt);}
\node[above] at (1,0) {$C_1$};
\node[above,ink] at (4.5,0) {$\rho$};
\node[above] at (8,0) {$W$};
\node[above,ink] at (12,0) {$\RR_{W^{-1}}$};
\node[above] at (16,0) {$W^2$};
\node[right,ink] at (16,4) {$\LL_{W^{-1}}$};
\node[below] at (16,8) {$W$};
\node[below,sea] at (12.5,8) {$\rho$};
\node[below] at (9,8) {$C_9=C_1$};
\node[anchor=east,sea,align=right] at (5.35,6.7) {Eight block\\transitions};
\end{tikzpicture}
\caption{The two orders of operations for $d=8$ and $N=1$. A step to the right
appends a block, and a step down deletes a block on the left.
The upper and right edges give the original path. The staircase
and the bottom edge give the reordered path. Each shaded square
interchanges two operations while leaving at least one block intact.}
\label{fig:grid}
\end{figure}

Across each shaded square, deleting $C_i$ interchanges with appending
some $C_j$ with $j\ge i+2$. Even after we subdivide the square into
single-letter steps, every vertex still contains $C_{i+1}$ and is
a reduced subword of the periodic word. Hence every small square
avoids $E$. Interchanging its two steps preserves the displacement.
This uses the same finite set $E$ for every $N$.

The staircase consists of the $d$ paths from $C_i$ to $C_{i+1}$
in \eqref{eq:edge}, ending at $C_{d+1}=C_1$. The bottom edge then
repeats $\rho$ by periodicity. Cancelling the displacement of $\rho$
from the two routes proves \eqref{eq:grid}.

\smallskip
\noindent\emph{Why a quadrilateral?}
In a cyclically reduced product $u v u^{-1}v^{-1}$, every transition
internal to $u$ occurs in reverse in $u^{-1}$ and cancels by
\eqref{eq:turn}. The same holds for $v$. Only the four junctions
remain. We will choose the ends of $u,v$ to give these junctions
a nonzero total weight.

Label the blocks $P_1,\ldots,P_4$ and give the directed edge $ij$
weight $\sigma(P_i,P_j)$. By \eqref{eq:turn} every directed triangle
has weight $3$ modulo six. Consider the three triangles
\[
                        123,\qquad 134,\qquad 142
\]
with the indicated cyclic orientations. Any two traverse their common
edge in opposite directions, so their weights add to the weight of a
quadrilateral. Each triangle has weight $3$ or $9$ modulo twelve.
Two have the same residue, so their quadrilateral has weight
$6$ modulo twelve.

Call its four blocks $A,B,C,D$ in cyclic order. To obtain edge $AB$
at the junction $u\mid v$, we want the last block of $u$ to be
$A^{-1}$ and the first of $v$ to be $B$. Edge $CD$ at
$u^{-1}\mid v^{-1}$ determines the two remaining ends. Thus take
\[
 w=[u,v]=
 \underbrace{C A^{-1}}_{u}\,
 \underbrace{B D^{-1}}_{v}\,
 \underbrace{A C^{-1}}_{u^{-1}}\,
 \underbrace{D B^{-1}}_{v^{-1}} .
\]
This word is cyclically reduced since the four blocks are distinct.
Its junctions contribute $AB,DA,CD,BC$, precisely the four desired
edges. By \eqref{eq:grid}, the displacement
of $\CC_{w^{-1}}$ at $w^N$ is its weight. Passing to the inverse
lift $\CC_w$ negates this integer because $w^N$ is fixed. The powers
are distinct, so replacing the representative of the lift affects
at most finitely many of them.
\end{proof}

\section{Two paths of six reflections}\label{sec:six}

We have produced a conjugation with odd winding at infinitely many
fixed points. To rule out this winding we will build a second path
for the same lift, beginning with reflection about an arbitrary
$z\in\G$. At each stage we may require finitely many tests
\begin{equation}\label{eq:test}
                  p z^\epsilon q\in\adm,\qquad
                  p,q\in F,\quad\epsilon=\pm1 .
\end{equation}
The coefficients must be chosen independently of $z$. This restriction
will turn the obstruction to winding into the covering
\eqref{eq:tests}.

\subsection{Four reflections for one translation}
At the level of base maps the prefix formula \eqref{eq:prefix} holds
for any commutator $w=[u,v]$. Moving its starting index from $1$ to
$t$ gives, with $r=uvu^{-1}$,
\[
          L_w=s_{rt}s_{uvt}s_{ut}s_t .
\]
Indeed, conjugate \eqref{eq:prefix} for $u,v$ by $R_{t^{-1}}$,
which fixes $L_w$ and sends each $s_p$ to $s_{pt}$.
Our task is to prove the identity for the \emph{particular lifts}
already chosen on $H$. Equality of the base maps alone does not
determine the winding.

\begin{lemma}\label{lem:four}
Let $u,v\in H$, $r=uvu^{-1}$ and $w=[u,v]$. For either line below
there is a finite list of tests \eqref{eq:test} in the variable $t$
such that the identity holds whenever the tests hold.
\begin{align}
       \LL_w&=\hs_{rt}\hs_{uvt}\hs_{ut}\hs_t ,
                                                   \label{eq:left}\\
       \RR_w&=\hs_{tr^{-1}}\hs_{t(uv)^{-1}}\hs_{tu^{-1}}\hs_t .
                                                   \label{eq:right}
\end{align}
\end{lemma}
\begin{proof}
Treat the two actions together. Write $M_p$ for $\LL_p$ or $\RR_p$
and $p\cdot t$ for $pt$ or $tp^{-1}$, respectively. Require
$t\in\adm$ and put $T=\hs_t$. For $p=r,uv,u$ apply
Lemma~\ref{lem:transport} to write $\hs_{p\cdot t}=M_p T M_p^{-1}$.
All the test points have the allowed form because, for $c\in I$
and $f,g\in F$, the reflection $s_c$ sends $f t^\epsilon g$ to
$(cg^{-1})t^{-\epsilon}(f^{-1}c)$.

Expanding these conjugates and multiplying adjacent translations gives
\begin{align*}
 \hs_{r\cdot t}\hs_{(uv)\cdot t}\hs_{u\cdot t}\hs_t
    &=M_r T M_{r^{-1}uv} T M_{(uv)^{-1}u} T M_{u^{-1}} T\\
    &=M_r (T M_u T)\, M_{v^{-1}}\, (T M_u T)^{-1}.
\end{align*}
It therefore suffices to prove one commutation relation,
\begin{equation}\label{eq:mixed}
                    [T M_u T,M_{v^{-1}}]=1.
\end{equation}
At the level of base maps it holds because a reflection interchanges
left and right translations. More precisely,
\[
            s_t L_u s_t=R_{t^{-1}ut},\qquad
            s_t R_u s_t=L_{tut^{-1}} .
\]

For the left action apply Lemma~\ref{lem:commute} with $V=It$.
The reflections $s_{ct}$ for $c\in I$ are the conjugates of $s_c$
by $R_{t^{-1}}$. They therefore generate a group containing both
$R_{t^{-1}ut}$ and $L_{v^{-1}}$. To check the form of the tests,
start anywhere in $It$. At the end of every complete left translation
and every reflection $s_t$ the point lies in $Ft$, since
\[
                     L_p(ft)=pft,\qquad s_t(ft)=f^{-1}t
                    \qquad(p\in H,\ f\in F).
\]
Inside a translation the intermediate reflections have fixed indices
in $I$, so each intermediate test also contains just one occurrence
of $t$ or $t^{-1}$. The path is finite, and its coefficients are
determined by $u,v$ and $I$.

For the right action use $V=tI$, conjugate by $L_t$, and replace
$Ft$ by $tF$. Here $R_p(tf)=tfp^{-1}$ and $s_t(tf)=tf^{-1}$.
This proves \eqref{eq:mixed} in both cases. The product of four
reflections thus reduces to $M_r M_{v^{-1}}=M_w$.
\end{proof}

\subsection{Joining the two paths}
\begin{proposition}\label{prop:six}
Let $u,v\in H$ and $w=[u,v]$. There is a finite list of tests
\eqref{eq:test} such that, if any $z$ satisfies them all, the
displacement of $\CC_w$ vanishes at all but finitely many fixed
points of its base map.
\end{proposition}
\begin{proof}
In $\CC_w=\LL_w\RR_w$, first use \eqref{eq:right} with starting
index $z$. The last reflection applied has index $zr^{-1}$, where
$r=uvu^{-1}$. Start the left path at exactly this index, so that
the two consecutive reflections cancel. Explicitly, put $t=zr^{-1}$.
Then
\begin{equation}\label{eq:six}
\begin{aligned}
 \CC_w
   &=(\hs_{rt}\hs_{uvt}\hs_{ut}\,\textcolor{sea}{\hs_t})
      (\textcolor{sea}{\hs_t}\,\hs_{z(uv)^{-1}}\hs_{zu^{-1}}\hs_z)\\
   &=\hs_{rt}\hs_{uvt}\hs_{ut}\hs_{z(uv)^{-1}}\hs_{zu^{-1}}\hs_z .
\end{aligned}
\end{equation}
Substituting $t=zr^{-1}$ into the tests from Lemma~\ref{lem:four}
preserves the form \eqref{eq:test}. We have therefore obtained a
six-step path whose first reflection is $\hs_z$.

Six steps alone leave room for one full turn. Include also the tests
with $u,v$ interchanged. Since $[v,u]=w^{-1}$, we now have a path
for $\CC_w^{-1}$ with the \emph{same first reflection} $\hs_z$.
Fix a $z$ passing all the tests. At any common fixed point outside
the finite exceptional sets, the two displacements are $d$ and $-d$,
where $d\in6\Z$ by \eqref{eq:bound}. Their first contributions agree.
Only five steps on each path remain in the difference, so
\[
                    |2d|\le 5+5=10,\qquad 2d\in12\Z .
\]
Thus $d=0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tests}]
Take $C_0$ from Lemma~\ref{lem:fixed} and suppose that $C_0$ misses
$D_\chi$. Choose $u,v$ by Proposition~\ref{prop:nonzero} and then take
the finite list of Proposition~\ref{prop:six}. No $z$ can pass every
test. Otherwise the displacement of $\CC_w$ at $w^N$ would be both
zero and an odd multiple of six for all sufficiently large $N$.
Here $N$ may depend on $z$.

A failed test says that $p z^\epsilon q$ or its inverse belongs to
$D_\chi$. Taking $S_0$ to consist of all coefficients used in either
order, together with their inverses, gives \eqref{eq:tests}.
\end{proof}

\section{Consequences and questions}\label{sec:consequences}

\subsection*{Counting centres by length}
In a free group of finite rank $r\ge2$, use the word length of the
given basis and put $D=D_\chi\cap\Omega(P,Q)$. Let $L$ be the maximum
of $|\ell|+|r'|$ over the pairs $(\ell,r')$ in Theorem~\ref{thm:main}(2).
Every reduced word of length $n\ge1$, in one of its two orientations,
occurs intact in a word of $D$ of length between $n$ and $n+L$.
A word of length $n+t$ has only $t+1$ possible starting positions
for such a subword. Counting the two orientations gives
\[
  \bigl|\{d\in D:n\le |d|\le n+L\}\bigr|
       \ \ge\ \frac{2r(2r-1)^{n-1}}{2(L+1)} .
\]
This counts centres in a bounded interval of lengths. The argument
does not give a lower bound for every individual sphere.

\subsection*{Sparse sets of prescribed centres}
Banakh and Chervak~\cite[Problem~5]{BC} asked whether $c_3(F_2)$ is finite. Muliarchyk's finite-set construction rules this out. Corollary~\ref{cor:nu}
gives a countable set meeting every $D_\chi$. How slowly can such
a set grow? The covering allows us to choose one in advance that is
arbitrarily sparse, even if we ask for infinitely many hits with every
prescribed pair of ends.

\begin{corollary}\label{cor:sparse}
Let $F_r$ have finite rank $r\ge2$. For every nondecreasing $f:\mathbb N\to[0,\infty)$ tending to infinity, there is a set $C\subseteq F_r$ with $|C\cap B(n)|\le f(n)$ for all sufficiently large $n$ such that
\[
               |C\cap D_\chi\cap\Omega(P,Q)|=\infty
\]
for every three-colouring $\chi$ and every pair $P,Q$ of reduced words.
\end{corollary}
\begin{proof}
For $j\ge1$ put $C_j=B(j)\{z_j,z_j^{-1}\}B(j)$.
Choose the words $z_j$ successively so that $|z_j|-2j$ is positive,
exceeds all lengths in the preceding sets and satisfies
\[
                  f(|z_j|-2j)\ \ge\ \sum_{i=1}^j2|B(i)|^2 .
\]
Set $C=\bigcup_j C_j$. If $j$ is the last index with
$|z_j|-2j\le n$, only $C_1,\ldots,C_j$ can meet $B(n)$, and their
combined size is at most $f(n)$. Now fix $\chi,P,Q$. For every sufficiently large
$j$, the ball $B(j)$ contains all the outside words in
Theorem~\ref{thm:main}(2). Applying \eqref{eq:extend} to $y=z_j$
gives a member of $C_j\cap D_\chi\cap\Omega(P,Q)$. The separation
of lengths makes these members distinct.
\end{proof}

\subsection*{Two questions}
The covering radius cannot be bounded independently of the colouring,
as we saw in the introduction. The lower density in
Corollary~\ref{cor:balls}, however, ignores any finite initial gap. We ask the following for $F_2$.
\begin{enumerate}
\item For the standard word balls, is
\[
          \inf_{\chi:F_2\to\{0,1,2\}}
          \liminf_{n\to\infty}\frac{|D_\chi\cap B(n)|}{|B(n)|}>0\ ?
\]
\item Does every three-colouring admit a finite $K$ with $F_2=K D_\chi K$?
\end{enumerate}
In the second question the inverse set has been omitted. It enters
our argument at the very first step, since controlling both coordinates
of a colour pair requires testing both $c$ and $c^{-1}$.

\subsection*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex generated the main proof arguments and
the initial draft. They were also used to search the literature, check
the reasoning and revise the exposition. Python was used to check
selected word identities, the two path constructions and finite
instances of the argument for prescribed ends.
The proof of Theorem~\ref{thm:main} is self-contained. None of the
proofs depends on these computations.

\end{document}